\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,xcolor}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks
\title{\color{ink}\bfseries Two finite scans for extremal halving rates of rounded Collatz paths}
\author{Akram Younso\\{\small Project director and contact}\\{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We maximize the mean halving exponent of a closed rounded Collatz path subject only to a lower bound on its states. In the opposite direction we minimize the mean exponent over odd paths below a ceiling that allow arbitrary upward rounding. Each extremum is attained by a deterministic scan of one dyadic interval. At paired scales the cross product of their period lengths and exponent totals counts a set of matched states. A positive odd Collatz cycle forces equality throughout an interval determined by its minimum and maximum. These are necessary conditions on cycles. The general strict inequality needed to exclude all cycles in a prescribed range remains open.
\end{abstract}

\section{The two extremal problems}

In a positive odd Collatz cycle write $2^{a_i}x_{i+1}=3x_i+1$
with all $x_i$ odd. If the period has $K$ terms and $S=\sum a_i$,
then
\[
  S/K=\log_2 3+K^{-1}\sum_{i<K}\log_2(1+1/(3x_i)).
\]
Such comparisons between the counts of odd steps and halvings
are central to cycle length bounds. See Eliahou~\cite{e} and
Hercher~\cite{h}. We keep the integer rounding at each step.
Our question is which rates remain possible if only one of the
two inequalities in the odd iteration is imposed. The two
relaxations have different state spaces. Their comparison yields a
nonnegative integer rather than an estimate for a real logarithm.

A path here is a nonempty finite cyclic list of positive integers $n$
with an exponent $e\in\mathbb Z_{\ge0}$ at each transition $n\to t$,
including the closing transition. Its rate is the mean of the exponents.
For an integer $L\ge1$ put
\[
 I_L=[L,2L)\cap\mathbb Z,\qquad J_L=\{x\in I_L:4\nmid x\},\qquad
 b_L(x)=1+[3x+2\ge4L].
\]
Brackets denote indicators. Let $F(u)=u+[4\mid u]$. Our two maps are
\[
 T_L(z)=\left\lfloor(3z+2)/2^{b_L(z)}\right\rfloor,\quad
 U_L(x)=F\left(\left\lfloor3x/2^{b_L(x)}\right\rfloor+1\right).
\]
The first acts on $I_L$, the second on $J_L$.
For the first map the digit condition puts the quotient in the
required interval. For the second, when the digit is one we have
$3x\le4L-3$. When it is two we have $4L-2\le3x\le6L-3$.
In either case the argument of $F$ lies in $I_L$.
The largest member $2L-1$ is odd, so rounding up past multiples of
four stays in the interval.

Start the first scan at $L$ and the second at $F(L)$.
Stop each at the first repetition and average $b_L$ on the periodic part.
Write the answers as $R(L),C(L)$ respectively.

\paragraph{Theorem 1.}
The following extrema are attained, and either scan may start at
any point of its own grid without changing its answer.
\begin{align*}
 R(L)&=\max\{\text{rate}:2n\ge L,\quad t=\lfloor(3n+1)/2^e\rfloor\},\\
 C(L)&=\min\{\text{rate}:n\text{ odd},\ n<2L,\quad 3n<2^e t\}.
\end{align*}
All conditions apply at every position. There is no upper bound
in the first problem. In the second the inequality allows every
larger odd successor below the ceiling. Both answers are
nonincreasing in $L$, and $R(2j-1)=R(2j)$ for $j\ge1$.

\paragraph{Theorem 2.}
Take any cycles of $T_L$ and $U_{2L}$, of periods $p,k$ and
digit totals $r,s$ respectively. Then
\[
 ps-kr=\#\{(x,z): x+1=2z,\quad x\bmod8\in\{5,7\},
              \quad b_{2L}(x)=2\},
\]
where $x$ runs over the second cycle and $z$ over the first,
counting phases. For least periods,
\[
 0\le C(2L)-R(L)\le 1/\max(p,k).
\]
Indeed each state in either simple cycle can be paired at most once.
For $L=11$ the two cycles in chronological order are
\[
 (11,17,13,20,15),\qquad(22,34,26,41,31,25,38,29).
\]
The totals are $8,13$. The only counted pair is $(29,15)$, giving
$5\cdot13-8\cdot8=1$.

\paragraph{Cycle consequence.}
Let $m,P$ be the least and greatest odd entries of a positive
Collatz cycle. If $P/4<L\le2m$, then
\[
             C(2L)=S/K=R(L).
\]
Indeed its odd rows compete in both problems, giving
$C(2L)\le S/K\le R(L)$, while Theorem 2 gives the reverse order.
Thus \emph{every} choice of the two periodic parts avoids all counted
pairs for \emph{each} such integer $L$. In particular $P<4m$ forces
$R(m)=R(2m)$. For $P<8m$ the interval always contains $2m$.
A wide cycle may give an empty interval.

\section{Why the finite scans suffice}
We use the following cancellation repeatedly. Compare each transition
of one periodic list with every transition of another. Any quantity
depending on both current states has the same sum as the corresponding
quantity at both next states, since shifting both phase indices
permutes the Cartesian product. No relative primality of the periods
is required.

\subsection{Maximum with no upper cap}
Given a row of the first problem, normalize its two states by
\[
 2n=2^d z+u,\quad 2t=2^f w+v,\quad z,w\in I_L,\qquad
 0\le u<2^d,\quad0\le v<2^f .
\]
Choose $d$ largest with $2^d L\le 2n$, and similarly for $f$.
Then
\[
 2^{e+f}w\le 2(3n+1)<2^d(3z+3),\qquad
 3\cdot2^d z<2^e(2t+2)\le2^{e+f}(w+2).
\]
The last inequality uses $v+2\le2^{f+1}$.
Since $w+2\le 2L+1\le3z$, we have $a=e+f-d>0$.
Moreover $2^aw\le3z+2<8L$, so $a$ is one or two.
The change $f-d$ telescopes on a cycle.

Compare this projected row with $X\to Y=T_L(X)$ of digit $b$.
We claim
\[
                     [Y<w]+a\le[X<z]+b.                 \tag{1}
\]
For equal digits, $X\ge z$ implies $Y\ge w$. For $a<b$ there
is nothing to check. For $a=2,b=1$, the bounds $4L\le3z+2$
and $3X+2<4L$ give $X<z$, while
$w\le\lfloor(6L-1)/4\rfloor\le\lfloor(3L+2)/2\rfloor\le Y$.
Summing (1) proves the upper bound for the rate.

To see attainment write $B(z)=z/2$ for even $z$ and $B(z)=z$
otherwise. Put $n=B(z), t=B(w)$ for $w=T_L(z)$ and
$d=[z\text{ odd}], f=[w\text{ odd}]$. Then $2n=2^d z$,
$2t=2^f w$ and $e=b_L(z)+d-f\ge0$. For even $z$,
$2(3n+1)=3z+2$. For odd $z$, $3n+1=3z+1$ and the increment
to $3z+2$ changes no quotient on division by two or four,
since $3z+2$ is odd. Hence
$\lfloor 2(3n+1)/2^{b_L(z)+d}\rfloor=w$.
Dividing by the remaining $2^{1-f}$ and taking the floor
gives the required $t$. Rates agree around the cycle.

\subsection{Minimum for odd states}
For odd $n<2L$ take $d$ largest with $2^d n<2L$.
Set $z=F(2^d n)$. Then $z\in J_L$ and
\[
               2^dn\le z,\qquad 3z<2^d(3n+1).
\]
Indeed the possible increment costs three only when $d\ge2$.
Use $f,w$ for the successor. The row projects to
$3z<2^a w$ with $a=e+d-f$, which is positive since $3z>w$.
Again the rate is preserved.

For $X\to Y=U_L(X)$ with digit $b$ the comparison is
\[
                  b+[Y>w]\le a+[X>z].                    \tag{2}
\]
For equal digits and $X\le z$, $Y$ is the least allowed integer
strictly above $3X/2^b$, hence at most $w$. The case $b<a$ is
immediate. In the remaining case $b=2,a=1$ we have
$3z<2w\le4L-2\le3X$ and
$3X/4<3L/2\le3z/2<w$, so $X>z$ and $Y\le w$.
Sum (2) over both periods to prove the lower bound.

For attainment write $X=2^d n$ and $Y=2^f t$ with $n,t$ odd.
The exponents $d,f$ are zero or one by the definition of $J_L$.
Thus $e=b+f-d\ge0$ and $3n<2^e t$ follows from $3X<2^b Y$.
This proves both extremal formulas. Enlarging $L$ shrinks the
first competitor class and expands the second. The first depends
on $L$ only through $\lceil L/2\rceil$, proving the last assertions.

\section{An exact comparison of the two scans}
Write $y=U_{2L}(x), w=T_L(z)$ and $b=b_{2L}(x), a=b_L(z)$.
Let $H(x,z)$ indicate the pair condition of Theorem 2. We prove
\[
              [x<2z]+b=[y<2w]+a+H(x,z).                  \tag{3}
\]
Since $2w-1$ is odd, rounding away from multiples of four cannot
cross the threshold $2w$. Thus $y<2w$ exactly when
$3x+2^b<2^b(2w)$.

First suppose $b=a$, put $q=2^b$, and let $r$ be the remainder
of $3z+2$ modulo $q$. The last strict inequality becomes
\[
                         3(2z-x)>q-4+2r .
\]
For $q=2$ the right side is $-2$ or zero. The only possible
disagreement with $x<2z$ would require $x=2z$ and $r=0$,
which makes $z$ even and $4\mid x$. For $q=4$ the right side
is $2r$. A gap $2z-x=2$ could fail only at $r=3$, when
$z\equiv3\pmod4$ and again $4\mid x$. A gap of one fails
exactly for $r=2,3$, or $z\equiv0,3\pmod4$, giving precisely
the two contact residues. All other gaps give agreement.

For $b=1,a=2$, $3x\le8L-3$ and $3z\ge4L-2$ force $x<2z$
because equality would require $3z=4L-2$ and $4\mid x$.
Here $y>3L$ while $2w<3L$. For $b=2,a=1$ the thresholds give
$x>2z$, and $3x/4<3L<2w$ gives $y<2w$. There is no contact
in either case. This proves (3). Summation cancels the two
order indicators and proves Theorem 2.

\section{Computational checks and scope}
At $L=20$ the cycles $(20,31,23,35,26)$ and
$(41,62,47,71,54)$ both have rate $8/5$. Nevertheless the
map $x\mapsto\lfloor x/2\rfloor$ fails to intertwine the indicated
steps from 71 and 35. The images are 27 and 26 respectively.
Equal rates alone do not identify the two trajectories.

The script \texttt{odd\_ceiling.py} checks 261,620 pairs of rows
for (3) and 173,880 projected odd transitions. The separate
\texttt{rounded\_pressure.py} checks 213,210 projected floor rows
and uses exact rational comparisons to test $R(m)=R(2m)$.
A strict inequality $R(b)>R(2a)$ certifies every $m\in[a,b]$
by monotonicity. Through $2^{36}$ there are 59 such covering
intervals in the replay. The remaining indices, checked separately,
are precisely $1,3,4$, $11$ through $20$, and $59$ through $73$.
These are equalities of rates, not asserted cycle minima.
No finite test here establishes the general Collatz conjecture.
These computations concern the rounded scans. They are not a record
for direct verification of individual Collatz trajectories.

\paragraph{Additional verification.}
The maximum comparison (1) and the paired identity (3) have standalone
Lean checks. For (3) the code writes $x+1\le 2z$ for the strict order
test. Its extra hypothesis $z\le 2L-1$ or $z$ even follows from $z<2L$.
The bound on the number of counted pairs uses least periods, while
the identity itself needs no such restriction.

\section*{Proof status and contributions}
Akram Younso directed the project. AI agents developed the mathematical
arguments, wrote the exposition and implemented the checks. No independent
human verification is claimed. The proofs above are mathematical arguments.
The accompanying Lean file checks the local comparison (1) and the full local contact identity (3). The variational arguments and the summation over periods are proved here in prose. The executable experiments test finite instances.
\paragraph{Reproducibility.}
The \href{https://github.com/Aky-lab/rounded-collatz-extrema/releases/tag/v1.0}{version 1.0 archive} includes the code and replay instructions.
The manuscript and TeX source are licensed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\section*{Research support}
We welcome support for continued mathematical research, especially
access to computational resources for proof search, independent
verification and formalization. Interested laboratories can contact
the project director at the address above.
\end{document}